\documentclass[11pt]{article}
\usepackage[margin=0.93in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\jac}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\one}{\mathbf 1}
\newcommand{\lean}[1]{\texttt{#1}}
\title{A lower bound on Type II search depth\\in the Erd\H{o}s--Straus equation}
\author{Teruaki Murakami}
\date{December 8, 2026\\[0.4em]\small Prepared with ChatGPT}
\begin{document}
\maketitle

\begin{abstract}
Assume the generalized Riemann hypothesis for Dirichlet \(L\)-functions.
For each fixed \(0<\delta\le1\), there is a constant \(C_\delta>0\)
such that for every sufficiently large integer \(X\), at least
\[
 X\exp\!\left(-\frac{C_\delta\log X}{(\log\log X)^{\delta/2}}\right)
\]
primes in \((X/2,X]\) are \(1\bmod840\) and have no Type II witness
modulus at or below the threshold \((\log p)^2(\log\log p)^{1-\delta}\).
The modulus here is the divisor in Dahan's two-parameter criterion,
not the shift of the first denominator. We retain the small cofactor
in projecting possible witnesses, bound the total density of the
projected classes, and count surviving primes by a truncated
Bonferroni sieve. Normalized quadratic-character averaging imposes
the intermediate-prime conditions without multiplying the analytic
error by the number of character terms. The counting theorem is
formalized in Lean~4 with Dirichlet GRH as its explicit hypothesis.
\end{abstract}

\section{The search parameter and the result}

The Erd\H{o}s--Straus conjecture asserts that \(4/n\) is a sum of three
positive unit fractions for every integer \(n\ge2\). For prime \(p\),
Type~I and Type~II solutions have respectively one and two denominators
divisible by \(p\) \cite[\S2]{et}. We study a divisor used to construct
Type~II solutions, not an algorithm's running time.

A \emph{witness modulus} for \(p\) is a positive integer \(R\equiv3\pmod4\)
such that there are positive integers \(a,t\) with
\begin{equation}\label{eq:witness}
 at\mid (R+1)/4,\qquad R\mid pt+a .
\end{equation}
This is Dahan's criterion \cite[Theorem~3.9(ii)]{dahan1}, with his
\((s,u,a)\) equal to our \((R,a,t)\). To see the conversion, write
\(R=4ath-1\), \(v=(pt+a)/R\). Then \(pt+a+v=4athv\), so
\[
 \frac4p=\frac1{avh}+\frac1{ptah}+\frac1{ptvh}.
\]
The first denominator cannot be divisible by \(p\): otherwise,
after multiplying by \(p\), the right side would be at most \(3\).
The shift of the first denominator \(avh=(p+c)/4\) is
\(c=(a+v)/t\), not \(R\).
Write \(d_{\mathrm{II}}(p)\) for the minimum witness modulus,
using \(+\infty\) if none exists.

For fixed \(0<\delta\le1\), let \(N_\delta(X)\) count the primes
\(p\in(X/2,X]\) with \(p\equiv1\pmod{840}\) and
\(d_{\mathrm{II}}(p)>(\log p)^2(\log\log p)^{1-\delta}\).

\begin{theorem}\label{thm:main}
Assume Dirichlet GRH. For each \(0<\delta\le1\) there exist
\(C_\delta>0\) and \(X_0(\delta)\) such that, for every integer
\(X\ge X_0(\delta)\),
\[
 N_\delta(X)\ge X\exp\!\left(-\frac{C_\delta\log X}
                              {(\log\log X)^{\delta/2}}\right).
\]
\end{theorem}

Here Dirichlet GRH asserts that a zero of any Dirichlet \(L\)-function
in \(0<\Re s<1\) has \(\Re s=1/2\). The case \(\delta=1\) reaches
the exponent \(2\), and smaller fixed \(\delta\) gives a positive
power of \(\log\log p\) in addition. The lower bound is of size
\(X^{1-o(1)}\) for fixed \(\delta\); it does not assert positive
relative density among the primes. It also does not assert the
existence of a Type~II solution for the primes counted, or rule out
Type~I solutions.

\paragraph{Relation to previous work.}
Dahan \cite[Theorem~9.7(a)]{dahan2} uses the least prime in a
progression to obtain an infinite sequence with a lower bound of
logarithmic order for the same modulus, including under GRH.
The present result improves the scale for that modulus and gives
a quantitative count in every sufficiently large dyadic interval.
Dahan also bounds a separate product in the reconstruction,
which is not addressed here. Dahan's upper bounds for primes
missed by a box of auxiliary parameters \cite[Theorems~4.3,
4.18]{dahan1}, and fixed-shift Type~II upper bounds such as
\cite[Theorem~2]{md}, use different cutoffs. Dahan's use of
Bonferroni truncation and CRT in an exceptional-set upper bound
\cite[\S7]{dahan2} is also distinct: we seek a lower bound on
primes missed by \emph{every} witness modulus up to a growing
threshold, not an upper bound on failures of the equation itself.

\paragraph{Proof outline.}
Fix a witness cutoff \(B\). We force all small primes to have
positive quadratic symbol at \(p\). If a witness of size at most
\(B\) exists, a larger prime factor \(q\) must carry the negative
symbol. Its cofactor \(s\) is small, so \(p\equiv1\pmod s\).
Keeping this restriction when projecting to \(q\) makes the
sieve sparse. The middle range of primes, too expensive to fix
to one progression, is handled by normalized character averaging.
These two savings leave a positive weighted count at the endpoint.

\section{Compatible forbidden classes}

If \(R\) is a witness for \(p\), then
\begin{equation}\label{eq:jac}
 \jac pR=-1 .
\end{equation}
Indeed, for any odd divisor \(d\) of \((R+1)/4\), reciprocity
and \(R\equiv-1\pmod{4d}\) give \(\jac dR=1\). If \(2\mid
(R+1)/4\), then \(R\equiv7\pmod8\) and \(\jac2R=1\).
Consequently both \(\jac aR\) and \(\jac tR\) equal \(1\).
Taking symbols in \(pt\equiv-a\pmod R\) proves \eqref{eq:jac};
see also \cite[Theorem~2.4(b)]{dahan2}.

Choose \(7\le y\le z\) with \(B\le yz\) and \(B<z^2\), and set
\[
 M=840\,\operatorname{lcm}(1,\ldots,y),\quad
 I=\{\ell\text{ prime}:y<\ell\le z\},\quad
 \mathcal Q=\{q\text{ prime}:z<q\le B\}.
\]
Start with primes \(p\equiv1\pmod M\) for which
\(\jac p\ell=1\) for every \(\ell\in I\).
For \(q\in\mathcal Q\), define \(\Omega_q\) to consist of the
residues \(b\bmod q\) for which there are integers \(1\le s\le y\)
and \(p'\ge1\) such that \(qs\le B\), \(p'\equiv1\pmod s\),
\(p'\equiv b\pmod q\), and \(qs\) is a witness for \(p'\) in the
sense of \eqref{eq:witness}. No primality of \(p'\) is required.
Set \(w_q=|\Omega_q|/(q-1)\) and \(\mu=\sum_{q\in\mathcal Q}w_q\).

If a starting prime \(p\) has a witness \(R\le B\), some prime
\(q\mid R\) has \(\jac pq=-1\) by \eqref{eq:jac}. Every prime at
most \(z\) has symbol \(1\) at \(p\), so \(q>z\).
Writing \(R=qs\), we have \(s\le B/q\le y\) and \(p\equiv1\pmod s\).
Thus \(p\bmod q\in\Omega_q\). Conversely, we need no implication
from a forbidden class to the existence of a witness for \(p\).
Avoiding all these classes is sufficient.

Every \(b\in\Omega_q\) satisfies \(\jac bq=-1\).
To see this, apply \eqref{eq:jac} to \(p'\) and \(qs\);
the contribution from \(s\) equals \(1\) since \(p'\equiv1\pmod s\).
Hence \(\Omega_q\) lies among the nonzero nonsquares and
\(0\le w_q\le1/2\).

\section{A bound for the total forbidden density}

\begin{lemma}\label{lem:density}
Uniformly for the parameters above, for every fixed \(\eta>0\),
\(\mu\ll_\eta B^{1/6+\eta}\).
\end{lemma}

\begin{proof}
For a compatible residue, retain the cofactor \(s\) and write
\(qs+1=4ath\) with \(h\ge1\). The congruence modulo \(s\) gives
\(s\mid a+t\). Since \(4ath\equiv1\pmod s\), this implies
\begin{equation}\label{eq:three}
 s\mid a+t,\qquad s\mid 4a^2h+1,\qquad s\mid4t^2h+1.
\end{equation}
Choose a largest entry of \((a,t,h)\), breaking ties arbitrarily.
Write the other two as \((u,v)\), with the ordering shown below:
\[
\begin{array}{c|c|c}
 \text{largest entry}&(u,v)&\text{integer divisible by }s\\ \hline
 h&(a,t)&u+v\\
 t&(a,h)&4u^2v+1\\
 a&(t,h)&4u^2v+1
\end{array}
\]
The largest entry is at least both \(u\) and \(v\), so
\((uv)^3\le(ath)^2\le B^2\). Once \(q,s,u,v\) and the row are
fixed, the third entry is determined by \(qs+1=4ath\).
Thus each choice yields at most one class \(b\equiv-at^{-1}\pmod q\).

For a fixed row and \((u,v)\), let \(P(u,v)\) be the integer
in the last column. For each divisor \(s\mid P(u,v)\), a valid \(q\)
must satisfy \(qs+1\equiv0\pmod{4uv}\). If this congruence is
solvable, \(s\) is coprime to \(4uv\) and it selects one residue
class modulo \(m=4uv\). Among all integers \(z<q\le B\) in
one such class, there is at most one with each quotient
\(j=\lfloor q/m\rfloor\). The contribution of \(j=0\) to the
sum of \(1/(q-1)\) is at most \(1/z\). For \(j\ge1\),
\(1/(q-1)\le2/(mj)\). Thus the sum is at most
\(1/z+2H_B/m\), where \(H_B=\sum_{j\le B}1/j\).

We may enlarge the count to all pairs with \(1\le u,v\le B\)
and \(uv\le K=\lceil B^{2/3}\rceil\).
Their number is at most \(K H_B\), and their reciprocal
products sum to at most \(H_B^2\). Let
\(D_B=\max_{1\le n\le 4B^3+2}\tau(n)\). Summing the preceding
bound over the at most \(D_B\) divisors, all pairs and all
three rows gives
\[
 \mu\le 3D_B\left(\frac{K H_B}{z}+\frac{H_B^3}{2}\right).
\]
There is no charge for multiplicity: counting repeated
residues only increases the upper bound. Finally \(z>\sqrt B\),
\(H_B\le1+\log B\), and \(D_B\ll_\epsilon B^\epsilon\)
for every \(\epsilon>0\) by the elementary divisor bound.
Absorbing the logarithms proves the lemma.
\end{proof}

\section{Prime counts with quadratic conditions}

For a Dirichlet character \(\chi\bmod D\), extended by zero
on nonunits, define
\[
 F_\chi(x)=\sum_{p<x}(\log p)(1-p/x)\chi(p).
\]
Under Dirichlet GRH, uniformly for integers \(x\ge144\),
\begin{equation}\label{eq:twisted}
 F_\chi(x)=\one_{\chi=\chi_0}\,\frac x2+
                 O\bigl(\sqrt x\log^2(xD)\bigr).
\end{equation}
We use the Bach-type smoothed character estimate, including
imprimitive characters, from the pinned formal library
\cite{bach,bslean}, and the smoothed principal estimate
\cite[Lemma~1, eq.~(3)]{mtt}. More explicitly, the von Mangoldt
sum for the nonprincipal characters is bounded by a constant
times \(\sqrt{x}\log(xD)\); restricting the unrestricted
principal sum to units removes at most \(\omega(D)\log x\).
Passing from prime powers to primes costs
\(O(\sqrt{x}\log^2 x)\): there are at most \(\log x/\log 2\)
exponents \(j\ge2\) and at most \(\sqrt x\) bases for each.
In the Lean development the explicit bound in \eqref{eq:twisted}
is \(200\sqrt{x}\log^2(xD)\). Its right-half nonvanishing input
follows from Dirichlet GRH in the strip and nonvanishing on
\(\Re s\ge1\) away from the principal pole.

\begin{lemma}\label{lem:mask}
Let \(Q\ge1\), \(b\) be a reduced class modulo \(Q\), and \(I\)
a finite set of odd primes not dividing \(Q\). Put
\(D=Q\prod_{\ell\in I}\ell\). Sum \((\log p)(1-p/x)\) over
primes \(p<x\) in that class, coprime to \(D\), with
\(\jac p\ell=1\) for every \(\ell\in I\). Under Dirichlet GRH
the sum is
\[
 \frac{x}{2\varphi(Q)2^{|I|}}+
                     O\bigl(\sqrt x\log^2(xD)\bigr),
\]
with an absolute implied constant, independent of \(|I|\).
\end{lemma}

\begin{proof}
On the units modulo \(D\), expand the class indicator by
characters modulo \(Q\), and expand each quadratic indicator
as \((1+\chi_\ell(p))/2\), where \(\chi_\ell\) is the quadratic
character modulo \(\ell\). The terms lift to Dirichlet
characters modulo \(D\); as characters modulo \(D\) they vanish
on nonunits. Their coefficients have absolute value
\(1/(\varphi(Q)2^{|I|})\), so their absolute values sum to \(1\).
Exactly one term is principal: if the product uses a quadratic
character at \(\ell\), the CRT gives a unit that is a nonsquare
at that \(\ell\) and \(1\) at \(Q\) and at every other prime
in \(I\). The product has value \(-1\) there. If no quadratic
character is used, the lift from \(Q\) is principal only for
the principal character of \(Q\), again by CRT. Its coefficient
is \(1/(\varphi(Q)2^{|I|})\). Now apply \eqref{eq:twisted}
and the triangle inequality.
\end{proof}

For \(X\ge288\) a multiple of four, use the weight
\begin{equation}\label{eq:tent}
 W_X(p)=\frac{\log p}{X}\bigl((X-p)_+-2(3X/4-p)_+
                            +(X/2-p)_+\bigr),\qquad
 t_+=\max(t,0).
\end{equation}
It is nonnegative, vanishes outside \((X/2,X)\), and is at
most \(\log X\) on the interval. The sum with this weight,
in the setting of Lemma~\ref{lem:mask}, has main term
\(X/(16\varphi(Q)2^{|I|})\) and the same shape of error with
\(x\) replaced by \(X\). Indeed, multiply the three sums in
the lemma by their endpoints, take the combination
\(1,-2,1\), and divide by \(X\). For the main term the numerator
is \(X^2-2(3X/4)^2+(X/2)^2=X^2/8\).

\section{The sieve and the endpoint choice}

Let \(S\subseteq\mathcal Q\), \(Q_S=M\prod_{q\in S}q\) and
\(C_S=\prod_{q\in S}|\Omega_q|\). Among starting primes
(the class \(1\bmod M\), with all the middle quadratic conditions),
let \(\mathcal M_X(S)\) be the sum of \(W_X\) over those in the
forbidden class set at every \(q\in S\). Because the classes at
the selected primes are reduced, these intersections consist
of exactly \(C_S\) reduced classes modulo \(Q_S\), by CRT.
They are coprime to every prime in \(S\); when imposing the
quadratic conditions they are also coprime to every prime in
\(I\). The preceding weighted form of Lemma~\ref{lem:mask}
therefore gives
\begin{equation}\label{eq:moment}
 \mathcal M_X(S)=\frac{X}{16\varphi(M)2^{|I|}}\prod_{q\in S}w_q
       +O\!\left(C_S\sqrt X\log^2\!\left(X Q_S\prod_{\ell\in I}\ell\right)\right).
\end{equation}
The empty subset gives the starting prime count.

For an odd integer \(k\), the alternating sum of these moments
over \(|S|\le k\) is a lower bound on the weight of primes
avoiding all the forbidden classes. Pointwise this follows
by evaluating the truncated alternating binomial sum at the
number of forbidden conditions a prime satisfies. The same
alternating sum on the main-term side retains at least half
the full product if \(k\ge10(1+\mu)\). In fact,
\(\prod_q(1-w_q)\ge e^{-2\mu}\), and the absolute omitted tail
is at most
\[
 \sum_{j>k}\frac{\mu^j}{j!}
       \le \sum_{j>k}3^{-j}
       =\tfrac12\,3^{-k}\le\tfrac12 e^{-2\mu}.
\]
The first inequality follows by expanding \(\mu^j\) and
using \(j!\ge(j/e)^j\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First let \(X\) be a large multiple of four. Fix \(\delta\) and put
\[
 T=\log X,\qquad L=\log T,\qquad V=\frac{T}{L^{\delta/2}},\qquad
 B=\lceil V^2 L\rceil,\quad y=\lceil V\rceil,\quad z=\lceil2VL\rceil .
\]
For large \(X\) these satisfy \(B\le yz\), \(B<z^2\) and
\(7\le y\le z\). The cutoff dominates
\((\log p)^2(\log\log p)^{1-\delta}\) for primes in the interval
because \(V^2L=T^2L^{1-\delta}\) and both factors are nondecreasing
there. The Chebyshev bounds
\(\log\operatorname{lcm}(1,\ldots,y)\ll y\),
\(\pi(z)\ll z/\log z\) and \(\sum_{\ell\le z}\log\ell\ll z\)
give
\[
 \log M\ll V,\qquad |I|\ll V,\qquad
 \log\prod_{\ell\in I}\ell\ll VL .
\]
Here the second bound uses \(\log z\asymp L\).
Lemma~\ref{lem:density} with \(\eta=1/12\) gives
\(\mu\ll B^{1/4}\ll T^{3/4}\), using \(B\ll T^3\).
Choose the least odd \(k\ge10(1+\mu)\). Then
\(k\log(1+B)=o(T)\) and \(\mu=o(V)\).

The sieve main term is at least
\[
 \frac{X}{32\varphi(M)2^{|I|}}e^{-2\mu}
     \ \ge\ X e^{-O_\delta(V)}.
\]
The number of subsets in the sum is at most \((1+B)^k\);
also \(C_S\le B^k\). The logarithm in \eqref{eq:moment} is
\(O_\delta(TL)\), since it is bounded by the sum of
\(T,\log M,k\log B\) and the logarithm of the middle prime product.
Thus the sum of absolute errors is \(X^{1/2+o(1)}\).
Since \(V=o(T)\), it is smaller than half the lower bound
for the main term for all sufficiently large \(X\).
Dividing by the maximum weight \(T\) leaves at least
\(X e^{-C_\delta V}\) surviving primes, with an enlarged
constant. The coverage argument proves the desired bound
on the witness modulus for every survivor.

For general integer \(X\), use the largest multiple of four
\(Y\le X\). The interval \((Y/2,Y]\) loses at most three integers
when restricted to \((X/2,X]\); the witness condition depends
only on \(p\), not on the choice of endpoint. Also \(Y=X+O(1)\)
and \(\log Y/(\log\log Y)^{\delta/2}\sim V\). The lower bound
at \(Y\) tends to infinity. Increasing \(C_\delta\) and
\(X_0(\delta)\) absorbs these changes and proves the claim.
\end{proof}

\section{Formal verification}

The repository \href{https://github.com/planicrand/erdos-straus-depth-lean}
{\lean{planicrand/erdos-straus-depth-lean}} contains the Lean source
and build log. The entry point is
\lean{ESCDepthEndpoint.Integration.endpoint\_counting\_bound}.
Its conclusion counts a finite set in the interval with the
strict inequality against every witness modulus. The proof above
uses asymptotic notation for the parameter bookkeeping; Lean
uses explicit inequalities and a finite parameter budget.

\begin{center}
\begin{tabular}{@{}p{0.33\linewidth}p{0.61\linewidth}@{}}
\textbf{Step} & \textbf{Declaration (short name)}\\
\hline
Witness coverage & \lean{compatible\_coverage}\\
Total forbidden density & \lean{strong\_global\_density\_bound}\\
Quadratic conditions & \lean{maskedCesaro\_error\_GRH}\\
CRT and finite sieve & \lean{compatible\_moment\_GRH},
                       \lean{finite\_endpoint\_GRH}\\
Parameter growth and rounding & \lean{endpoint\_budget\_growth},\newline
                                  \lean{endpoint\_counting\_from\_growth}
\end{tabular}
\end{center}

The command \lean{lake env lean -j2 ESCDepthEndpoint.lean}
completed in Lean 4.36.0 using the pinned Bach--Sorenson library
\cite{bslean} and Mathlib revision
\href{https://github.com/leanprover-community/mathlib4/commit/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}
{\lean{fc4f59e577fe}}.
For the main theorem, \lean{\#print axioms} reports
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound},
with no \lean{sorryAx}. Dirichlet GRH is a hypothesis of the
theorem, not an added Lean axiom. This check does not constitute
a proof of GRH or of the Erd\H{o}s--Straus conjecture.

\paragraph{AI disclosure.}
ChatGPT assisted with proof development, Lean formalization and
verification, and the drafting and editing of the manuscript.

\end{document}